\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Tae Coshida},pdftitle={One finite complex with unchanged topological complexity for infinitely many odd sphere factors}}
\newtheorem{thm}{Theorem}
\newtheorem{lemma}[thm]{Lemma}

\newtheorem{prop}[thm]{Proposition}
\newcommand{\TC}{\operatorname{TC}}
\newcommand{\cat}{\operatorname{cat}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\R}{\mathbb R}
\newcommand{\bd}{\partial}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\TT}{\mathcal T}

\newcommand{\OO}{\mathbb O}
\newcommand{\inn}[2]{\langle #1,#2\rangle}

\title{\vspace{-1.5em}\bfseries One finite complex with unchanged topological
complexity for infinitely many odd sphere factors}
\author{Tae Coshida}
\date{\small Preprint, version 1 \quad 2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We construct a simply connected finite CW complex $Y$ with one cell in
each of dimensions $0,2,10,11,43$. In the normalized convention,
$\TC(Y)=\TC(Y\times S^{8m-1})=3$ for every integer $m\ge 1$.
The case $m=1$ answers a question of Gonz\'alez, Grant and Vandembroucq.
The lower bound detects the third suspension of a map whose fourth
suspension vanishes. For the upper bound we extend compatible data on
three faces of a product of disks. Seven tangent vector fields let us
use one such extension throughout the sequence. We give a geometric
proof and a Lean formalization of both complexity statements.
\end{abstract}

\section{The question and the construction}

For a path connected space $Z$, write $\TC(Z)$ for the least $s$ for which
$Z\times Z$ admits an open cover by $s+1$ sets with continuous local sections
of the free path endpoint map $Z^I\to Z\times Z$ \cite{Farber,GGV}. Here $I=[0,1]$
and paths have the compact-open topology. Farber's original count is one greater than our normalized value.
We also normalize Lusternik--Schnirelmann category, so a nonempty
contractible space has category zero.
Local rules need not preserve base points. Equivalently the two projections
are homotopic on each open set, by the exponential law.

For category, Iwase \cite{Iwase} gave finite counterexamples to the
proposed rule that a sphere factor always raises the value by one.
Gonz\'alez, Grant and Vandembroucq \cite[Eq.~(1), Problems~1.6(c)]{GGV}
ask if a finite complex can retain its topological complexity after taking
the product with an odd-dimensional sphere. They attribute the general
additivity question to Jessup, Murillo and Parent and give counterexamples
for even sphere dimensions.
Garc\'ia-Calcines and Vandembroucq \cite[Thm.~2.2]{GV} give sufficient
conditions for additivity involving weak topological complexity and dimension.
We use the numbering of the fourth arXiv version of \cite{GGV}
and the journal numbering of \cite{GV} (Theorem~11 in its first preprint).

\begin{thm}\label{main}
Let $B=S^{10}\vee S^{11}$ and let $w:S^{20}\to B$ attach the top cell of
$S^{10}\times S^{11}$. With $v:S^{42}\to S^{20}$ specified in Section~\ref{seed}, put
\[
 X=B\cup_{wv}D^{43},\qquad Y=X\vee S^2 .
\]
Then $Y$ is simply connected, with one cell in each of dimensions
$0,2,10,11,43$, and
\[
 \TC(Y)=\TC(Y\times S^7)=3,\qquad \TC(S^7)=1.
\]
\end{thm}

\begin{thm}\label{family}
For the same $Y$ and every integer $m\ge 1$, put $k=8m-1$. Then
\[
     \TC(Y\times S^k)=\TC(Y)=3,\qquad \TC(S^k)=1 .
\]
\end{thm}

Both spaces require exactly four local rules. Additivity would predict
five for the product. This answers part (c) affirmatively, leaving
the two-cell question in part (b) separate.

The five cells give the stated finiteness and simple connectivity directly.
The models for the complex and the path spaces used here are metrizable.
On a compact time interval the compact-open topology agrees with
uniform convergence for a compatible bounded metric. We use the zero-cell as
base point, whose inclusion is a closed cofibration.

\paragraph{Strategy.}
Throughout the proof $p=10$, $q=11$ and $n=p+q+2=23$.
We construct a suspension with the following properties.
\[
 v:S^{2n-4}\longrightarrow S^{n-3},\qquad
 \Sigma^3v\not\simeq *,\qquad \Sigma^4v\simeq * .                 \tag{1}
\]
The map $\Sigma^3v:S^{45}\to S^{23}$ represents the Whitehead square
up to sphere identifications. There are two different uses of suspension. The smash of the two projections
on $X$ and the coordinate on $S^2$ detects $\Sigma^3v$. The upper bound
uses the vanishing in (1) to compress pairs of coordinates. The key point
is compatibility of the pairwise compressions on the boundary of a third disk.

\paragraph{Earlier constructions.}
Stanley \cite[Sec.~5]{Stanley} studies category for an attachment of the
form $[\iota_2,\iota_3]\Sigma\beta$ on $S^2\vee S^3$, with
$\Sigma\beta$ essential and $\Sigma^2\beta$ null. His proof of
Theorem~5.3 also introduces a sphere mapping by the Whitehead product.
Here the map preceding the product survives three suspensions.
The extra $S^2$ summand lets us detect that third suspension by restricting
the endpoints to two different summands. A separate compatibility argument
is needed for the upper bound on the space of endpoint pairs.

\section{An explicit suspension parameter}\label{seed}

The existence of a fourfold desuspension of the Whitehead square
on $S^{23}$ follows from the vector field result
\cite[Cor.~1.3]{Fields}. Adams credits the desuspension construction
to James in \cite[Sec.~9]{Fields}. We give coordinates to pin down
the attaching map. Write $N_j=(1,0,\ldots,0)\in S^j$,
and $\lambda(t,x)=(2t-1,2\sqrt{t(1-t)}\,x)$.
The coordinate formula uses unreduced suspension, preserving $t$.
When comparing with smash products or the suspension splitting we collapse
the basepoint meridian. This is a natural homotopy equivalence for based
CW spaces since the meridian is a contractible subcomplex. For $v$ use
its suspension pole as base point. For the product fold below one can
use a point on the corner of the product boundary.
Write $|\cdot|$ for Euclidean length and $\norm{\cdot}$ for the
chosen disk norm, taking the maximum on products and the sup norm on cubes.
Identify $\bd[-1,1]^j$ with $S^{j-1}$ by Euclidean normalization,
with inverse $u\mapsto u/\norm{u}_\infty$. Send a point $z$ in the cube
to $\lambda(\norm{z}_\infty,z/|z|)$, using the south pole at zero.
The product of these maps on the $p$ and $q$ blocks, restricted to the
boundary, specifies $w$. In particular $w(N_{p+q-1})=(N_p,-N_q)$.
The attaching map need not send the north pole to the wedge point.
All disks below may be changed radially to Euclidean disks.

\paragraph{Four columns.}
On each of the three eight-dimensional blocks of $\R^{24}$ apply the following four
operators to $(a,b,c,d,e,f,g,h)$ in the indicated order.
\[
\begin{array}{c|rrrrrrrr}
0&-b&a&-d&c&-f&e&h&-g\\
1&-c&d&a&-b&-g&-h&e&f\\
2&-d&-c&b&a&-h&g&-f&e\\
3&-e&f&g&h&a&-b&-c&-d .
\end{array}
\]
Call the resulting operators on $\R^{n+1}$ $B_i$. The table gives
$B_i^t=-B_i$ and $B_i^tB_j+B_j^tB_i=2\delta_{ij}I$ by multiplication.
For $y\in S^{n-1}\subset\R^n$ write $B_i(0,y)=(-y_i,J_i y)$,
numbering from zero. For $0\le t\le1$ and $c=\sqrt{1-t^2}$ define
\[
 F_i(t,y)=c e_i+(1-c)y_i y+tJ_i y .
\]
The columns are orthonormal. Indeed $\inn{y}{J_i y}=0$,
$\inn{J_i y}{J_j y}=\delta_{ij}-y_i y_j$ and
$\inn{e_i}{J_j y}=-\inn{e_j}{J_i y}$, by the same identities with the
first coordinate vector. Substitution gives $\inn{F_i}{F_j}=\delta_{ij}$.

\paragraph{The representative.}
For unit vectors $a,b$ with $a\ne-b$ let
\[
 T_{a,b}z=z-\frac{\inn{z}{a+b}}{1+\inn{a}{b}}(a+b).
\]
Start with $A_0=I$, and at step $i$ put $a=A_i F_i(t,y)$ and
$A_{i+1}=T_{e_i,e_i}T_{a,e_i}A_i$. This sends column $i$ to $e_i$ and
fixes the previously straightened columns. To see that the denominator
is positive, form $M_{ij}=\delta_{ij}+\inn{A F_i}{e_j}$ on the remaining
indices, with $A$ the current transformation. Initially the symmetric part
is $(1+c)I+(1-c)y_{[4]}y_{[4]}^t$, with $y_{[4]}$ the first four entries.
A pivot at $k$ replaces the remaining entries by
$M_{ij}-M_{ik}M_{kj}/M_{kk}$. Its quadratic form on $x$ with $x_k=0$
equals $u^tMu$ for $u=x-e_k(x^tMe_k)/M_{kk}$. This proves positivity
inductively, without symmetry of $M$. Thus $A(t,y)=A_4$ is continuous
and $A(0,y)=I$.

Write $R_y=I-2yy^t$ and $Q(y)=A(1,y)R_y A(1,-y)^{-1}$.
Since $R_y F_i(1,-y)=-F_i(1,y)$, we have $Q(y)=(-I_4)\oplus D(y)$
with $D(y)\in O(n-4)$. For $(a,b)\in S^{2n-5}\subset\R^{n-4}\oplus\R^n$ set
\[
 f(a,b)=\big(2|b|^2-1,\,2|b|D(b/|b|)a\big),\qquad v=\Sigma f.    \tag{2}
\]
The second component is zero at $b=0$. This gives a continuous map to
$S^{n-4}$, including the locus $a=0$.

\begin{lemma}\label{square}
The map in (2) satisfies (1).
\end{lemma}
\begin{proof}
On $S^{2n-1}$ use coordinates $(\sqrt{1-s}\,x,\sqrt{s}\,y)$,
$x,y\in S^{n-1}$. Consider $J(Q)=\lambda(s,Q(y)x)$.
Rotating the first output pair by $(u,v')\mapsto(-v',u)$ makes the
first height a nonnegative multiple of the first input coordinate.
On the equator for this coordinate the new height vanishes. The remaining
coordinates define the same formula with one fewer negative direction.
In detail, if the input is $(a,b)$ with $b=\sqrt{s}\,y$, the first
two outputs before rotation are $(2|b|^2-1,-2|b|a_{\rm lead})$, where $a_{\rm lead}$
denotes the leading entry of $a$. Deleting that entry on $a_{\rm lead}=0$
leaves $2|b|^2-1$ as the new first output.
Compare the rotated map with the suspension of that restriction. They
agree when the leading input coordinate is zero. Away from there their heights have the same weak
sign and the suspension height is nonzero, so they are never antipodal.
Normalize their straight-line interpolation. Repeating four times gives
$J(Q)\simeq\Sigma^4 f$. Replacing 1 by $t$ in the two occurrences of $A$
shows $J(Q)\simeq J(R)$.

We identify $J(R)$ with the fold of the attaching map for $S^n\times S^n$.
Radially send the displayed join coordinates to
$(\sqrt T x,\sqrt L y)$ on the product boundary, where
$M=\max(s,1-s)$, $T=(1-s)/M$, $L=s/M$.
Use squared radial parameter for these disk quotients, which simply
reparametrizes the quotient disks. The fold is $\lambda(T,x)$ when
$L=1$ and $\lambda(L,y)$ when $T=1$. Rotate the output in the plane of
the first axis and $y$, from the axis toward $y$, with cosine $1-2hL$
and sine $2\sqrt{hL(1-hL)}$ at time $h$. At $s=0$ this does nothing,
and at $s=1$ it is independent of $x$. At $h=1$ the $T=1$ branch is
the south pole and the $L=1$ branch is $\lambda(1-T,R_y x)$.
On $T=1$ the expression $\lambda(1-T,R_y x)$ also equals the
south pole. Interpolating $1-T$ to $s$ now finishes the comparison.
At $s=0$ and $s=1$ the width remains zero throughout.

Nullity of the fold would extend the identity on both axes to a unital
multiplication on $S^n$. Adams' theorem \cite[Thm.~1.1.1]{Adams} rules this
out. Here the primary mod-two obstruction already suffices.
The Hopf construction on such a multiplication would have a cone with
generator $u$ of degree 24 and nonzero square in degree 48.
The only nonzero reduced cohomology groups are in degrees 24 and 48.
The Adem relation
\[
 Sq^8Sq^{16}=Sq^{24}+Sq^{23}Sq^1+Sq^{22}Sq^2+Sq^{20}Sq^4
\]
then gives $Sq^{24}u=0$ since the intermediate groups vanish.
Finally, the suspension of the wedge inclusion into a product has a
left homotopy inverse, by pinching and applying the two projections.
The suspended attaching map is therefore null, as is its fold. This proves
both claims. The calculation of nullity is unchanged by passing between
free and based classes since the target spheres are simply connected.
\end{proof}

\section{The obstruction to three rules}\label{low}

Use $D=D^{2n-3}$, $E=D^{n-2}$ and the radial extension
$g:D\to E$ of $v$. Let $Q_E:E\to S^p\times S^q$ be the product
characteristic map for $w$. There is a map $F=(F_1,F_2):X\to S^p\times S^q$
equal to the inclusion on $B$ and $Q_Eg$ on $D$. Consider
\[
 U(x,z)=F_1(x)\wedge F_2(x)\wedge z,\qquad X\times S^2\longrightarrow S^n .
\]
The product characteristic map $Q_E$ induces a homeomorphism
$E/\bd E\cong (S^p\times S^q)/(S^p\vee S^q)=S^p\wedge S^q$,
since it is bijective off the collapsed subsets and the quotient
spaces are compact Hausdorff.
After the smash quotient and collapse of $B\wedge S^2$ the induced map
$S^{2n-1}\to S^n$ is $\Sigma^3v$ up to sphere identifications. Indeed,
$g$ modulo boundaries is the suspension of $v$, and the last smash adds two.
This description uses $B$ as a whole and does not require $w(N)$ to be
the base point.

Neither quotient kills this class. For $B\wedge S^2\to X\wedge S^2$
the relevant preceding group in the cofiber sequence is
$[\Sigma^3 B,S^n]=0$ since $p+3,q+3<n$. For
$X\vee S^2\to X\times S^2$ the connecting map is null by the suspended
splitting just used. Exactness at the base point in each sequence suffices.
Consequently $U$ is not freely null-homotopic either.

We use the wedge lower bound $\cat(X\times S^2)\le\TC(X\vee S^2)$
of Dranishnikov \cite{Dra}, also given in \cite[Cor.~2.9]{GLO}.
Here is the argument in the form needed for the obstruction.
Suppose three local rules covered $Y\times Y$. Restrict to $X\times S^2$
and project the paths to the two wedge summands, reversing the second
path. This contracts both coordinates to the respective base points on
each open set. Shrink the three open sets to closed sets still covering
the compact metric space. For each choose a continuous time cutoff equal
to one on its closed set and supported inside the given open set.
Apply the first contraction to the input of $F_1$, the second to that
of $F_2$, and the third to $z$, with times multiplied by the respective
cutoffs. At every point at time one some smash factor is the base point.
This contradicts non-nullity. Thus $\TC(Y)\ge3$, a lower bound inherited
by $Y\times S^k$ by retraction.

\paragraph{A second check of the product lower bound.}
For $k=8m-1$, restrict the initial endpoint to $S^{10}$ at a fixed
point of $S^k$ and the final endpoint to $S^2\times S^k$.
Project forward paths by $F_1$ on $X$, extended constantly over $S^2$,
and reversed paths by the collapse of $X$ times the identity on $S^k$.
On each domain this contracts the inclusion into
$S^{10}\times S^2\times S^k$ to a constant. The three positive-degree
generators from the factors have nonzero product over $\mathbb F_2$.
If three categorical opens covered this product, each generator would
lift relative to its corresponding open, so their product would lift
relative to the whole space and vanish. This check does not give
the lower bound on $Y$ itself.

\section{Moving the top cell to a smaller disk}\label{stage}

For the upper bound the two copies of the top cell serve as inputs to
a filling. We first replace their outputs by disks of dimension 21.
We need a particular domination of $Y$, including information on the
characteristic map $q_D:D\to Y$. Write $W=B\vee S^2$.
\begin{lemma}\label{domin}
There are a compact metrizable space $P=L\cup_\beta E$, maps
$\sigma:Y\to P$, $e:P\to Y$ with $e\sigma\simeq\id$, and a cover of $P$
by three open sets $U_0,U_1,U_2$ contractible in $P$, with $U_2=P\setminus L$.
On the inner half of the disk of $Y$ one has $\sigma q_D(d/2)=\chi g(d)$
where $\chi:E\to P$ is the characteristic map. The rest maps into $L$.
\end{lemma}
\begin{proof}
Let $J$ be the unreduced suspension of $S^{n-4}\cup_f D^{2n-4}$, where
$v=\Sigma f$. Suspending the two characteristic maps gives
$j:S^{n-3}\to J$ and $c:D\to J$ with $c|_{\bd D}=jv$.
Indeed the suspension of the disk is a disk by taking horizontal slices
of radius $\sqrt{1-h^2}$ at height $h$. In these coordinates the boundary
is precisely the suspension of its boundary sphere. Thus $J$ has the
adjunction presentation $S^{n-3}\cup_v D$. Join $W$ and $J$ at $w(N)$
and $j(N)$ to form $L$. Define $e_0:L\to Y$ by inclusion on $W$, by
$w$ on $j$ and by $q_D$ on $c$, using the matching boundary values.

Write $p_i(s,x)=\lambda(1-s,x)$ for points of $S^{i+1}$, $x\in S^i$.
Put $z(s)=|2s-1|$ and
\[
 k_i(\rho p_i(s,x))=p_i(1-\rho+\rho z(s),x).
\]
The value is independent of direction at the center and on the two
polar radii. Put $k=k_{2n-5}$ and $l=k_{n-4}$. Then $lg=vk$.
On the first half of the latitude interval define
$\beta(p_{n-4}(s,x))=j(p_{n-4}(z(s),x))$ and on the second use
$w$ in place of $j$. The values agree at the midpoint. Since
$e_0\beta=w l|_{\bd E}$, we can extend $e_0$ by $e\chi=w l$.

We give both homotopies needed on the annulus simultaneously. In
$M=\{(d,a)\in D\times L:q_D(d)=e_0(a)\}$ consider
$P_0(u)=(u,wv(u))$ on $\bd D$ and $P_1(d)=(d,c(d))$ on $D$.
They agree at the north pole. First reparametrize the latitude of
$P_0$ linearly from $s$ to $\max(0,2s-1)$. Keeping the second half fixed,
on the first half use $P_1((1-t)N+t p_{2n-5}(z(s),x))$.
At $s=0$ we have $p_{2n-5}(1,x)=-N$, independent of $x$.
At $s=1/2$ the argument of $P_1$ stays at $N$.
This gives $(T,H)$ in $M$ from $(u,wv(u))$ to $(k(u),\beta v(u))$.

Use $H$ going inwards on the outer annulus, $d\mapsto\chi g(2d)$
for $\norm d\le 1/2$ and inclusion on $W$ to define $\sigma$. Glue $T$ and $k$
in exactly the same way to obtain a self-map $d_0$ of $D$ fixing $\bd D$.
Then $e\sigma q_D=q_Dd_0$. Straight interpolation from $d_0$ to the
identity, constant on the boundary, proves the domination.

Finally $J$ is a suspension and $W$ a wedge of spheres. Their union at
the specified points has category at most one. To spell out the base
point issue, the joint can be made a vertex by subdivision of the sphere
in $W$. Moving the base point along a path gives the same pointed homotopy
type for well-pointed connected CW spaces, by homotopy extension.
Collapsing a suspension meridian over a vertex is a homotopy equivalence,
so $L$ has the type of a suspension. A collar of the attaching boundary
gives an open neighborhood of $L$ in $P$ retracting by deformation onto $L$.
Pull back its two categorical opens and add the open cell $P\setminus L$.
All contractions can end at one point since $P$ is path connected.
The adjunctions are on compact metric spaces along closed subsets, with
closed equivalence relations, so the quotients are compact metrizable.
\end{proof}

\section{Filling three faces}\label{faces}

Write $\TT(A,B,C)$ for the part of a product of three closed disks on
which at least two coordinates lie on their respective boundaries.
All product disks use the maximum of the component norms. In particular
$\bd(A\times B)$ means that at least one coordinate is on its boundary.
We use $D^2$ and $E^2$ here for the Cartesian squares of the two disks.
In our application the three input dimensions are $43,43,7$.
The boundary has dimension 92. Extending each pair separately still
leaves a compatibility question on this boundary.

\begin{lemma}\label{fill}
Suppose $D$ has positive dimension, $g:D\to E$ sends boundary to boundary, and $C$ is a positive
dimensional disk. Suppose that the product map $g\times\id$ on the respective boundaries
extends to
\[
 A:D^2\longrightarrow\bd(E\times D),\qquad
 G:D\times C\longrightarrow\bd(E\times C).
\]
Put $A'=(\id_E\times g)A$, $U=D^2\times C$ and $Q=\TT(E,E,C)$.
An extension over $U$ exists for the map $\omega:\bd U\to Q$ defined by
\[
 \omega(x,y,z)=
 \begin{cases}
 (g(x),G_1(y,z),G_2(y,z))&x\in\bd D,\\
 (G_1(x,z),g(y),G_2(x,z))&y\in\bd D,\\
 (A'(x,y),z)&z\in\bd C .
 \end{cases}                                                   \tag{3}
\]
\end{lemma}
\begin{proof}
The boundary conditions give agreement on intersections. Fix
$d_0\in\bd D$, $a_0=g(d_0)$ and $z_0\in\bd C$. We first show that
$\omega$ factors up to homotopy through
\[
 \pi:M=\TT(E,D,C)\longrightarrow Q,\qquad (a,b,z)\mapsto(a,g(b),z).
\]
On any disk $J$ use the retraction of its cylinder to the bottom and wall
\[
 h_J(t,ru)=\big(\max(0,(1+t)r-1),\,\min(1,(1+t)r)u\big),\quad
 \norm u=1,
\]
with value $(0,0)$ at $r=0$. If $h_D(t,y)=(s,b)$, let
$S_t(y,z)=(b,(1-s)z+s z_0)$. This preserves $\bd(D\times C)$.
In particular $S=S_1$ sends $(y,z)$ to $(y,z_0)$ if $y\in\bd D$.
Replace $\omega$ by $\omega'=\omega\circ(\id\times S)$.

Write $V=D^2$. Given $A(x,y)=(a,b)$ and $S(b,z)=(b',z')$ put
$N=(a,b',z')$ and $J=(a,G(b',z'))$. Then $J$ takes values in $Q$.
Indeed if $a$ is interior, $b\in\bd D$ forces $(b',z')=(b,z_0)$.
On $V\times\bd C$ one has $N\in M$ and $J=\pi N$.
Indeed $S$ preserves the product boundary, and when $a$ is interior
both $b'$ and $z'$ are on their boundaries.
On $\bd V\times C$ one has $J=\omega'$. When $x\in\bd D$,
$A(x,y)=(g(x),y)$ gives the first branch of (3) after applying $S$.
When $y\in\bd D$, $S(y,z)=(y,z_0)$ and both expressions are
$(g(x),g(y),z_0)$.

On $V\times\bd C$, writing $S(y,z)=(v,q)$, define $L$ to be
$(G_1(x,q),v,G_2(x,q))$ if $v\in\bd D$ and $(A(x,v),q)$ if $q\in\bd C$.
These formulas agree on the overlap. They give $L\in M$, $\pi L=\omega'$
and $L=N$ on $\bd V\times\bd C$. Let $R_t$ contract $V$ linearly to
$o=(d_0,d_0)$. Extend the deformation $N(R_t(-),z)$ on the wall of
$V$ to a deformation $L_t$ of $L$ on $V\times\bd C$ by $h_V$.
On $\bd U$ glue $\pi L_t$ to $J(R_t(-),z)$ on the other face.
At $t=1$ we have $N(o,z)=(a_0,d_0,z_0)$, so $L_1$ glues to that
constant to give $\delta:\bd U\to M$. Thus $\omega\simeq\pi\delta$.

We next split the map $\pi$. For independent pairs
$(a,b)\in\bd(E\times D)$ and $(a',z)\in\bd(E\times C)$ let
$(e,c)=G(b,z)$. Then $(a,e),(a',c),(e,c)$ all belong to their product
boundaries. The first two assertions use the boundary conditions of $G$
when $a$ or $a'$ is interior. For $t=1$ or $a=a'$ use the following rule.
\[
 \begin{array}{ll}
 ((1-s)a,e',c), & c\in\bd C,\quad h_E(t,e)=(s,e'),\\
 ((1-s)a',e,c'),& e\in\bd E,\quad h_C(t,c)=(s,c').
 \end{array}                                                    \tag{4}
\]
The outputs belong to $Q$. In the first case, if $e'$ is interior,
then $e$ is interior, $s=0$ and $a$ is on the boundary. The other case
is symmetric. On the overlap the first coordinates are $(1-t)a$ and
$(1-t)a'$, equal under the stated alternative.
At $t=1$ this defines a map $H$ of the two independent pairs.
On $M$ take $a=a'$ and use the whole homotopy. There
$G(b,z)=(g(b),z)$, so
$\pi\simeq H(\operatorname{pr}_{12},\operatorname{pr}_{13})$.
Moreover $H((a,b),(a_0,z_0))$ depends only on $(a,g(b))$ by (4),
via a continuous map on $\bd(E\times E)$ obtained by inserting
$(e,c)=(g(b),z_0)$.

This factorization is important because nullity of both projections
of a map to $Q$ alone need not imply its nullity.
The projections of $\omega$ to positions $12$ and $13$ deform linearly
to $A'(x,y)$ and $G(x,z)$ respectively. On each face they agree with
their destinations or share a stationary boundary coordinate. Both
destinations extend over $U$, so we can contract to the values at
$(d_0,d_0,z_0)$. Thus $\operatorname{pr}_{13}\delta$ contracts to $(a_0,z_0)$,
and $(\id\times g)\operatorname{pr}_{12}\delta$ contracts to $(a_0,a_0)$.
Applying these homotopies successively to $H$ proves $\omega$ null.
Its null-homotopy gives the desired filling by radial extension.
\end{proof}

For our $g$ a two-factor extension against a $j$-disk is possible exactly
when $\Sigma^j v$ is null. Indeed the boundary of the product is the
join of the boundaries, by using the ratio of the two radii, and the
induced map is the join with the identity. More explicitly, for radii $r,s$ with $\max(r,s)=1$ take join
parameter $s/(r+s)$, recovering both radii by rescaling their ratio to
maximum one. For $j=0$ use $v$ directly.
By (1) the exact threshold is $j=4$. Thus we can take $j=\dim D$ and
$j=7$ for the two inputs to Lemma~\ref{fill}. The threshold concerns
this extension problem alone.

\section{A relative filling that survives extra directions}\label{extra}

The argument requires no parallelization of the larger sphere. We can add a complementary vector space to the third disk while
acting on the new vector by scalar multiplication alone. We first arrange
one compatibility with a projection.

\begin{lemma}\label{relative}
Let $U$ be a disk, $A_0=\bd U$, and $r:Q\to P_0$ admit a section $s$.
Suppose $p:U\to P_0$ and $\omega:A_0\to Q$ come with homotopies
$\gamma:\omega\simeq sp|_{A_0}$ and $\beta:r\omega\simeq p|_{A_0}$.
There are an extension $m:U\to Q$ of $\omega$ and a homotopy
$K:rm\simeq p$ restricting to $\beta$ with its prescribed time parameter.
\end{lemma}
\begin{proof}
Extend the time variables constantly beyond the interval and put
\[
 J(v,a)=\begin{cases}r\gamma(-v,a)&v\le0,\\\beta(v,a)&v\ge0,\end{cases}
\quad
 L(u,a)=\begin{cases}sJ(1-3u,a)&0\le u\le2/3,\\
 \gamma(3-3u,a)&2/3\le u\le1.\end{cases}
\]
At the seam use $sr\gamma(1,a)=sp(a)$. Then $L(0,a)=sp(a)$,
$L(1,a)=\omega(a)$, and
$rL(u,a)=J(\max(1-3u,3u-3),a)$.
For $h_U(1,x)=(u,y)$ put $m(x)=sp(y)$ on the bottom and $m(x)=L(u,y)$
on the wall. For $h_U(1-t,x)=(u,y)$ put
\[
 K(t,x)=
 \begin{cases}
 p(y)&u=0,\\
 J(\max(1-3u,4t+3u-3),y)& y\in A_0 .
 \end{cases}
\]
These prescriptions agree on the overlaps. They give the required ends
by the formula for $rL$ and the bottom identity. On the wall $u=1-t$,
and $\max(3t-2,t)=t$.
\end{proof}

Apply this to (3) with $r$ projection to $\bd(E^2)$, $s(a,b)=(a,b,z_0)$,
$p(x,y,z)=A'(x,y)$. For $\gamma$ contract the domain of an extension
from Lemma~\ref{fill} to $(d_0,d_0,z_0)$ and reverse the analogous
contraction of $sp$. They agree at that point. For $\beta$ use the
straight interpolation of the first two coordinates as above. We choose
the extension $m$ supplied by Lemma~\ref{relative}. The conclusion
need not hold for an arbitrarily preassigned extension.

\begin{prop}\label{add}
Let $C$ be the fixed disk in (3) and $B(W)$ the unit ball of any
finite-dimensional normed real vector space. There is a filling from
$D^2\times C\times B(W)$ to $\TT(E,E,C\times B(W))$ with the following
properties.
On $x\in\bd D$ the first entry is $g(x)$ and the remaining entries
are independent of $x$. The analogous property holds for $y$.
On $(z,w)\in\bd(C\times B(W))$ the output is $(A'(x,y),z,w)$.
The last vector is a scalar multiple of $w$.
\end{prop}
\begin{proof}
Put $t=\norm w$, $(a,b)=K(t,x,y,z)$, $c=(1-t)m_3(x,y,z)+tz$ and
\[
 d=\max\{\min(\norm a,\norm b),\norm c,t\}.
\]
For $t>0$ we have $d>0$. At $t=0$ two of the three original entries
are on their boundaries and $d=1$. Use
\[
 \left(\frac{a}{\max(d,\norm a)},\
       \frac{b}{\max(d,\norm b)},\
       \frac{c}{d},\frac{w}{d}\right).                          \tag{5}
\]
At least one of $a,b$ has norm one because $K$ takes values in $\bd(E^2)$.
If the minimum attains $d$, both normalized entries are on the boundary.
Otherwise the last block is on its boundary. On $x\in\bd D$, the track
$\beta$ fixes $a=g(x)$ and $b,c$ depend only on $y,z,t$.
Thus $d$ is independent of $x$ there. The other face is symmetric.
When $z\in\bd C$ the track is constant with value $A'(x,y)$ and $c=z$.
At $t=1$ the same conclusion holds. In both cases $d=1$.
\end{proof}

For $W=0$ the construction recovers the controlled filling $m$.
This proof works in families. One may use a subbundle of a trivial real
vector bundle for $W$ and a norm restricted from the ambient space.
All the operations in (5) stay in that subbundle. In particular we never
have to choose local bases for its fibers.

\section{Endpoint pairs and four rules}\label{endpoints}

Take $k=8m-1$, $m\ge1$. Use $\R^{k+1}=\OO^m$, where $\OO$ denotes
the octonions. If $a=(a_j)\in S^k$, componentwise left multiplication
by the seven imaginary basis units gives seven orthonormal tangent
vectors $u_i(a)$. Indeed polarization of the norm identity gives
$\sum_j\inn{x a_j}{y a_j}=\inn{x}{y}$, including the case $y=1$.
For $W_a$ take the orthogonal complement of $a$ and the seven vectors.
Use (5) with $C=[-1,1]^7$ and $B(W_a)$ cut out by the ambient maximum
norm. This also covers $W_a=0$.

A point $(a,z,w)$ in this disk bundle gives an ordered pair $(a,b)$.
Let $\rho=\max(\norm z_\infty,\norm w_\infty)$ and $v=\sum_i z_i u_i(a)+w$.
Use Euclidean length in the following formula for the second endpoint.
\[
 b=(2\rho-1)a+2\sqrt{\rho(1-\rho)}\,\frac{v}{|v|},              \tag{6}
\]
with $b=-a$ at zero. Orthogonality gives $|b|=1$ and continuity at
zero follows from the prefactor. For fixed $a$ the whole boundary goes
to $a$, and the remaining points are bijective onto $S^k\setminus\{a\}$.
Indeed $\rho=(1+\inn{a}{b})/2$, and in the nonpolar case the direction
is determined by orthogonal projection of $b$ to $a^\perp$. Scaling to
radius $\rho$ in the block norm determines $v$. The source is compact,
as a closed subset of a product of compact sets. This proves that (6)
is a quotient presentation, also after multiplying by compact disks or
the time interval.

\paragraph{Descending the deformation.}
Regard $Y$ as the union of the closed inner disk and the closed remainder
$K_Y$ of Lemma~\ref{domin}. Use the presentation $D\amalg K_Y\to Y$.
Assign a disk coordinate $d$ to a point represented by $d\in D$ and a
fixed $d_0\in\bd D$ to a point of $K_Y$. Given two such coordinates $x,y$
and a representative $(a,z,w)$ of a sphere pair, interpolate linearly from
$(g(x),g(y),z,w)$ to (5). The last two blocks stay in the disk over $a$.
For an inner representative apply $\chi$ to the corresponding $E$ entry.
For an outer representative $u$ keep $\sigma(u)$ throughout.
At a seam $u=q_D(x/2)$ this is $\chi g(x)$. The auxiliary coordinate
$d_0$ only supplies an input to the filling. Convert the
last two blocks back by (6), keeping $a$ fixed.

At an inner-outer identification the corresponding disk coordinate is
on the boundary in either presentation. Proposition~\ref{add} keeps its
value equal to the original $\sigma$ value and ensures that
changing the representative cannot change the other entries.
When $b=a$ the third face keeps $(z,w)$ fixed and the first two entries
are independent of that boundary representative. Hence the homotopy
descends, by compactness and the Hausdorff property, to a deformation of
$\sigma\times\sigma\times\id$ on $Y^2\times(S^k)^2$. Write its final map
as $(u,u',a,b')$. At least two of
\[
                 u\in L,\qquad u'\in L,\qquad b'=a               \tag{7}
\]
hold everywhere. For an outer representative the corresponding condition
holds automatically. For an inner representative a boundary output is
sent to $L$.

\paragraph{Selecting the four rules.}
On $(S^k)^2$ use $V_0=\{(a,b'):b'\ne-a\}$ and
$V_1=\{(a,b'):b'\ne a\}$. On the first use normalized straight interpolation.
On the second follow $\cos(\pi t)a+\sin(\pi t)u_1(a)$ to $-a$, then
interpolate to $b'$ by the first rule. These are local rules for pairs.
They also show $\TC(S^k)=1$ since a global rule would contract the sphere.

Take the three ordered covers $(U_i),(U_j),(V_l)$ on the final coordinates.
Score each set by distance to its complement, with score one if the
complement is empty. For each triple restrict to its open membership set
and require its total score to exceed the score of every other triple
of the same index sum. The resulting opens with a given sum are disjoint.
To see coverage choose in each factor the least index of maximal score.
Each chosen score is positive. A different triple of the same sum has a
smaller index in some factor, so has strictly smaller total. By (7) at most
one of the final indices $2,2,1$ occurs in the chosen triple. If the last sphere index is one, both other indices are at most one.
If it is zero, at most one of the others is two. The sum is at most three. Grouping by sums $0,1,2,3$ gives four open sets.

On each triple connect the two $P$ entries using their contractions to
a common point. Apply $e$ to these paths, including the tracks of the
deformation and the homotopy from the identity to $e\sigma$ at the two
ends, reversed on the terminal side. For the sphere follow the local rule
to $b'$ and then the reversed endpoint track to $b$. Concatenation on
fixed time intervals gives continuous paths in the product. Disjointness
within a sum makes the rules continuous on each of the four opens.
Reordering the factors identifies the domain with $(Y\times S^k)^2$.
Thus $\TC(Y\times S^k)\le3$. Since $Y$ is a retract of the product,
Section~\ref{low} gives
\[
             3\le\TC(Y)\le\TC(Y\times S^k)\le3 .
\]
This proves Theorem~\ref{family} and its specialization
Theorem~\ref{main} at $m=1$.

\paragraph{Scope and detection.}
For the 43-dimensional example, products of positive-degree cohomology
classes vanish over any field by degree. Here zero divisors mean classes in the kernel of
diagonal pullback on $Y\times Y$. Each tensor summand of such a class
has positive degree in at least one factor. A product of three therefore
vanishes, since some factor receives two positive degrees. For generators $u,v$ in degrees 2 and 10 the product of
$u\otimes 1-1\otimes u$ and $v\otimes 1-1\otimes v$ is nonzero,
since its mixed terms have different bidegrees. Thus the
zero-divisor cup length is exactly two.
The $S^2$ retract also bounds the connectivity parameter in
\cite[Thm.~2.2]{GV} by two, so even a weak complexity of three would give
a dimension bound of only five there. We do not infer a converse for
sphere dimensions outside the displayed progression.

\section{Formal verification and scope}

The Lean development uses a subspace model for $X$. Set $h(d)=1-\norm d^2$
in the maximum norm. Adjoin to $B\times\{(0,0)\}$ the image
\[
 d\longmapsto (Q_E(g(d)),h(d),h(d)d).
\]
When $h>0$ division recovers $d$. At $h=0$ the only identifications are
those prescribed by $wv$. Compactness and Hausdorffness identify this
model with the adjunction space. The two axes in $X\times S^2$ give $Y$.

The file \texttt{Article20.lean} states the results using
\texttt{IndependentAudit.ReducedTC}. Its definition asserts existence of
a cover by $s+1$ open sets with continuous sections and minimality of $s$.
The companion file \texttt{Expect20.lean} restates the endpoint
condition directly for comparison by definitional equality.
Before this change of presentation, \texttt{R17.family} gives the
same values for the coordinate spheres using \texttt{AT3.ExactTC}.
For $k=7$, \texttt{R14.single} also gives the minimum cover sizes
using \texttt{R13.possible}.
The four declarations below are in the namespace \texttt{AT3.Article20}.
\begin{center}
\begin{tabular}{ll}
\hline
\texttt{cellRecord} & Topology, total cell count and occupied dimensions\\
\texttt{seven} & The three values in Theorem~\ref{main}\\
\texttt{sequence} & Theorem~\ref{family}, with Euclidean unit spheres\\
\texttt{unbounded} & For every $L\in\mathbb N$ an odd witness $k>L$\\
\hline
\end{tabular}
\end{center}
The last statement uses $m=L+1$. The first statement uses the cell
structure from \texttt{FiveCW11.lean}. The complexity statements
specialize \texttt{R17.explicitFamily}, which also gives the minimum
cover sizes. The map in (2) can be compared with
\texttt{seedFormula} in \texttt{Formula12.lean}. Each of its four
restrictions inserts a zero input coordinate and deletes the
corresponding signed output coordinate, retaining the height.

The formal proof uses a cochain obstruction to a multiplication on
$S^{23}$ and explicit relative homotopies in place of the appeal to
Adams and the cofiber exact sequences. The claims verified in Lean
are the statements indicated above. The independent lower bound for
the product, the cup-length comparison and the identifications between
the prose and the code are mathematical arguments in this article.

\paragraph{Disclosure.}
AI systems were used in mathematical exploration, proof development,
drafting and checking. The formal statements and the mathematical
interpretation of their definitions are separate objects of review.
This preprint has not undergone journal peer review.

\paragraph{Code availability.}
The Lean sources, verification instructions and manuscript are available at
\url{https://github.com/taecoshida/tc-ganea-odd-spheres}.


\begin{thebibliography}{99}\raggedright
\bibitem{Adams}
J. F. Adams, On the non-existence of elements of Hopf invariant one,
\emph{Ann. of Math.} (2) \textbf{72} (1960), 20--104.
\href{https://doi.org/10.2307/1970147}{doi:10.2307/1970147}.
\bibitem{Fields}
J. F. Adams, Vector fields on spheres,
\emph{Ann. of Math.} (2) \textbf{75} (1962), 603--632.
\href{https://doi.org/10.2307/1970213}{doi:10.2307/1970213}.
\bibitem{Dra}
A. Dranishnikov, On topological complexity and LS-category,
\href{https://arxiv.org/abs/1207.7309v2}{arXiv:1207.7309v2}.
\bibitem{Farber}
M. Farber, Topological complexity of motion planning,
\emph{Discrete Comput. Geom.} \textbf{29} (2003), 211--221.
\href{https://doi.org/10.1007/s00454-002-0760-9}{doi:10.1007/s00454-002-0760-9}.
\bibitem{GV}
J. M. Garc\'ia-Calcines and L. Vandembroucq, A study of the Ganea
conjecture for topological complexity by using weak topological complexity,
\emph{Math. Proc. Cambridge Philos. Soc.} \textbf{177} (2024), 241--261.
\href{https://doi.org/10.1017/S0305004124000215}{doi:10.1017/S0305004124000215}.
\href{https://arxiv.org/abs/2307.12965v1}{arXiv:2307.12965v1}.
\bibitem{GGV}
J. Gonz\'alez, M. Grant and L. Vandembroucq, Hopf invariants for sectional
category with applications to topological robotics,
\emph{Q. J. Math.} \textbf{70} (2019), 1209--1252.
\href{https://doi.org/10.1093/qmath/haz019}{doi:10.1093/qmath/haz019}.
\href{https://arxiv.org/abs/1405.6891v4}{arXiv:1405.6891v4}.
\bibitem{GLO}
M. Grant, G. Lupton and J. Oprea, A mapping theorem for topological complexity,
\emph{Algebr. Geom. Topol.} \textbf{15} (2015), 1643--1666.
\href{https://doi.org/10.2140/agt.2015.15.1643}{doi:10.2140/agt.2015.15.1643}.
\href{https://arxiv.org/abs/1312.7166}{arXiv:1312.7166}.
\bibitem{Iwase}
N. Iwase, Ganea's conjecture on Lusternik--Schnirelmann category,
\emph{Bull. London Math. Soc.} \textbf{30} (1998), 623--634.
\href{https://doi.org/10.1112/S0024609398004548}{doi:10.1112/S0024609398004548}.
\bibitem{Stanley}
D. Stanley, On the Lusternik--Schnirelmann category of maps,
\emph{Canad. J. Math.} \textbf{54} (2002), 608--633.
\href{https://doi.org/10.4153/CJM-2002-022-6}{doi:10.4153/CJM-2002-022-6}.
\end{thebibliography}
\end{document}